\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,decorations.pathreplacing}
\usepackage{xcolor}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A broken stick and a Feynman diagram},pdfauthor={Vamshi Jandhyala}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\theoremstyle{remark}

\definecolor{inkblue}{RGB}{40,76,105}
\definecolor{softblue}{RGB}{226,235,243}
\definecolor{rust}{RGB}{153,70,45}

\newcommand{\R}{\mathbb{R}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\abs}[1]{\left|#1\right|}

\title{A broken stick and a Feynman diagram}
\author{Vamshi Jandhyala}
\date{28 December 2026. Preprint, version 2; not peer reviewed}

\begin{document}
\maketitle
\vspace{-1em}

\begin{abstract}
Break a stick at five random points and use the six pieces, in a fixed order, as the edges of a
tetrahedron. How often does a tetrahedron exist? We show that the answer is a Feynman integral: up to an
explicit constant it is the three-loop tetrahedron vacuum diagram in four dimensions, with equal masses
and every propagator raised to the power $3/2$. The same argument works in every dimension, with the
complete graph $K_{n+1}$ in place of the tetrahedron, and for $n=2$ it gives the classical answer $1/4$ for
triangles. For the tetrahedron we also prove an exact and rapidly convergent series, whose terms come from $\pi$ and
$\Gamma(1/4)$ by a two-term rule with rational coefficients. It gives $0.01257499441669883314\ldots$ to any accuracy, and
corrects a value of $1/79$ reported from simulation. No finite closed form is known.
\end{abstract}

\section{Six pieces of a stick}

Take a stick of length $1$ and break it at five points chosen independently and uniformly at random.
Label the six pieces in order along the stick and lay them on the six edges of a tetrahedron in a fixed
way, as in Figure~\ref{fig:stick}. Write $p_3$ for the probability that some tetrahedron in space has
exactly these edge lengths.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.0,line cap=round]
  \def\cuts{0,0.9,2.3,2.9,4.4,5.3,6.6}
  \foreach \a/\b/\lab/\c in {0/0.9/12/inkblue,0.9/2.3/13/rust,2.3/2.9/14/inkblue!60,2.9/4.4/23/rust!60,4.4/5.3/24/inkblue!30,5.3/6.6/34/rust!30}{
    \fill[\c] (\a,0) rectangle (\b,0.32);
    \node[font=\footnotesize] at ({(\a+\b)/2},-0.28) {$\lab$};
  }
  \foreach \x in {0.9,2.3,2.9,4.4,5.3}{\draw[thick,white] (\x,-0.02) -- (\x,0.34);}
  \draw[->,>=Stealth,thick,gray] (6.9,0.16) -- (7.8,0.16);
  \begin{scope}[shift={(9.3,-0.6)}]
    \coordinate (1) at (0,0); \coordinate (2) at (2.4,0); \coordinate (3) at (1.0,1.9); \coordinate (4) at (1.8,0.62);
    \draw[line width=2.2pt,inkblue] (1) -- (2);
    \draw[line width=2.2pt,rust] (1) -- (3);
    \draw[line width=2.2pt,inkblue!60,dashed] (1) -- (4);
    \draw[line width=2.2pt,rust!60] (2) -- (3);
    \draw[line width=2.2pt,inkblue!30,dashed] (2) -- (4);
    \draw[line width=2.2pt,rust!30,dashed] (3) -- (4);
    \foreach \p/\pos in {1/below left,2/below right,3/above,4/below right}{\fill (\p) circle (1.6pt); \node[\pos,font=\footnotesize] at (\p) {$\p$};}
  \end{scope}
\end{tikzpicture}
\caption{A stick broken at five random points. The pieces go to fixed edges of a tetrahedron, here
$12,13,14,23,24,34$ in order. The question is whether a tetrahedron with these edge lengths exists.}
\label{fig:stick}
\end{figure}

The one-dimension-lower version is a classic. Stop and try it before reading on: break a stick at two
random points; how likely are the three pieces to form a triangle? The answer is $1/4$, because the
triangle exists exactly when no piece is longer than $1/2$, and each of the three ways to fail cuts off
a quarter of the triangle of possible lengths.

For the tetrahedron the four faces must satisfy the triangle inequality, but that is not enough. Douglas
Zare observed on MathOverflow that the twelve triangle inequalities cut out a polytope with $1/54$ of the
possible lengths~\cite{Zare}. Inside it a sixth-degree polynomial in the lengths, the Cayley--Menger
determinant, must also have the right sign, and this extra condition removes about a third of the
polytope. Benjamin Dickman asked in 2013 for the probability when the pieces may be laid on the edges in any order~\cite{MO,MSE}, and work on broken
sticks poses the tetrahedron as a natural next case~\cite[p.~31]{IP10}, \cite{Ver22}. The earlier answers give bounds and numerical
estimates, and one estimate for the fixed order, $1/79$, is reported in the comments of~\cite{MO}.

This note does not find a finite closed form either. It does two things. It identifies the number with an object
physicists have studied for decades, which shows why it is hard, and it gives an exact series for it. Write $N=n(n+1)/2$ for the number of edges of an
$n$-simplex and $U$ for the first Symanzik polynomial of the complete graph $K_{n+1}$ (defined in
Section~\ref{sec:tree}): for each spanning tree, multiply the variables of the edges \emph{not} in the
tree, and add over all spanning trees. Let $p_n$ be the probability that $N$ pieces of a randomly broken
stick, laid on the edges of an $n$-simplex in a fixed order, are its edge lengths.

\begin{theorem}\label{thm:main}
For every $n\ge 2$,
\begin{equation}\label{eq:main}
p_n=C_n\int_{\R_+^N}\frac{\prod_e \beta_e^{(n-2)/2}\,e^{-\sum_e\beta_e}}{U(\beta)^{(n+1)/2}}\,\dd\beta,
\qquad C_n=\frac{2^{N-n}}{\pi^{N/2}}\,\Gamma_n\!\left(\frac{n+1}2\right),
\end{equation}
where $\Gamma_n(a)=\pi^{n(n-1)/4}\prod_{j=0}^{n-1}\Gamma(a-j/2)$ is the multivariate gamma function.
\end{theorem}

For the tetrahedron, $C_3=4/\pi$ and the integrand is $\prod_e\beta_e^{1/2}e^{-\sum\beta_e}/U(\beta)^2$. In
the language of quantum field theory, Section~\ref{sec:feynman} shows that
\[
p_3=\frac{\pi^2}{16}\,T,\qquad
T=\int\frac{\dd^4k_1\,\dd^4k_2\,\dd^4k_3}{\pi^6}\prod_{\text{6 lines}}\frac1{(q^2+1)^{3/2}},
\]
the tetrahedron vacuum diagram of Figure~\ref{fig:k4}, with three loops in four Euclidean dimensions.
Section~\ref{sec:series}, new in this version, proves the series
\[
p_3=\frac{32}{81}\sum_{k=0}^\infty\binom{k+4}4\frac{d_k}{3^k}=0.01257499441669883314\ldots,
\]
in which the $d_k$ are found one after another by a simple rule (Theorem~\ref{thm:series}). A different convergent series with an error bound was announced
by Z.~He in December 2026~\cite{He26}. It expands the integral~\eqref{eq:main} into Gamma-function terms indexed by vectors of six integers, and its stated error bound after $N$ steps falls like $N^{-\varepsilon}$ for any $0<\varepsilon<1$; the bound here falls like $3^{-N}$, up to a polynomial factor. Theorem~\ref{thm:series} does not depend on
Theorem~\ref{thm:main}, which was the subject of version 1 of this note (10 October 2026) and of our
answer~\cite{MOans} on MathOverflow. Section~\ref{sec:series} ends with the link to counting tetrahedra with integer edges. Section~\ref{sec:numbers} compares the series with direct numerical integration and estimates $p_4$ by Monte
Carlo, and Section~\ref{sec:left} says what is still open, including the original question, in which the
pieces may be laid on the edges in any order.

\section{From a broken stick to a Gram matrix}\label{sec:gram}

Three classical facts turn the probability into an integral.

\emph{Exponential pieces.} If $E_1,\dots,E_N$ are independent with the exponential distribution of mean
$1$, then $(E_1,\dots,E_N)/\sum E_i$ has the distribution of the pieces of a stick broken at $N-1$
independent uniform points~\cite[Chapter~V, Theorem~2.2]{Dev86}; leonbloy used this for the present problem in 2013~\cite{Leo}. Whether given lengths form a simplex does
not change when they are all multiplied by the same positive number. So $p_n$ is also the probability
that $N$ independent exponential lengths $\ell_e$ form a simplex:
\[
p_n=\int_{\text{simplex lengths}}\prod_e e^{-\ell_e}\,\dd\ell .
\]

\emph{Schoenberg's criterion.} Number the vertices $0,1,\dots,n$ and write $\ell_{ij}$ for the length on
edge $ij$. Put
\begin{equation}\label{eq:gram}
G_{ij}=\tfrac12\bigl(\ell_{0i}^2+\ell_{0j}^2-\ell_{ij}^2\bigr)\qquad(1\le i,j\le n,\ \ell_{ii}=0).
\end{equation}
If the simplex exists with vertex $0$ at the origin and the other vertices at $x_1,\dots,x_n$, then
$G_{ij}=x_i\cdot x_j$ is their Gram matrix. Schoenberg proved the converse: the lengths belong to points of
$\R^n$ exactly when $G$ is positive semidefinite~\cite{Sch35} (see also~\cite[Section~2]{LLMM14}), and the
points span a genuine $n$-simplex exactly when $G$ is positive definite, since $\det G=(n!\,V)^2$ with $V$
the volume. For the triangle, $G=\begin{pmatrix}\ell_{01}^2 & \ast\\ \ast & \ell_{02}^2\end{pmatrix}$ with
$\ast=\tfrac12(\ell_{01}^2+\ell_{02}^2-\ell_{12}^2)$, and $\det G>0$ is Heron's formula in disguise.

\emph{Changing variables.} Formula~\eqref{eq:gram} is a linear bijection between the squared lengths
$q_e=\ell_e^2$ and the symmetric matrices $G$. The diagonal of $G$ copies $q_{01},\dots,q_{0n}$, and each
off-diagonal entry contributes a factor $-\tfrac12$, so $\dd G=2^{-n(n-1)/2}\dd q$, where $\dd G$ is
Lebesgue measure on the entries $G_{ij}$, $i\le j$. Since $\dd q_e=2\ell_e\,\dd\ell_e$ and
$N-n(n-1)/2=n$,
\begin{equation}\label{eq:pG}
p_n=2^{-n}\int_{G\succ0}\ \prod_e\frac{e^{-\ell_e}}{\ell_e}\,\dd G,
\end{equation}
where each $\ell_e$ is now the function of $G$ given by~\eqref{eq:gram}. Read~\eqref{eq:pG} as: integrate
over all simplices with vertex $0$ at the origin, described by their Gram matrices, with weight
$\prod_e e^{-\ell_e}/\ell_e$. The cone $G\succ0$ is simple. The weight is the hard part.

\section{From a Gram matrix to a graph polynomial}\label{sec:tree}

The weight $e^{-\ell}/\ell$ is a function of $\ell$, while $G$ is linear in $\ell^2$. The following
identity bridges the two. It is a Gaussian integral in disguise, and is often called the Schwinger
representation.

\begin{lemma}\label{lem:schwinger}
For $\ell>0$, $\displaystyle\frac{e^{-\ell}}{\ell}=\frac1{\sqrt\pi}\int_0^\infty t^{-1/2}\,
\exp\!\Bigl(-\ell^2t-\frac1{4t}\Bigr)\dd t$.
\end{lemma}

\begin{proof}
Put $t=s^2$. The integral becomes $2\int_0^\infty\exp(-\ell^2s^2-1/(4s^2))\,\dd s$. Complete the square:
$\ell^2s^2+1/(4s^2)=(\ell s-1/(2s))^2+\ell$, so the integral is $2e^{-\ell}\int_0^\infty
e^{-(\ell s-1/(2s))^2}\dd s$, and it remains to show that the last integral is $\sqrt\pi/(2\ell)$. The
substitution $s\mapsto 1/(2\ell s)$ maps
$(0,\infty)$ to itself and fixes $\ell s-1/(2s)$ up to sign, so averaging the integral with its image
gives $\int_0^\infty e^{-(\ell s-1/(2s))^2}\dd s=\tfrac12\int_0^\infty e^{-(\ell s-1/(2s))^2}
\bigl(1+\tfrac1{2\ell s^2}\bigr)\dd s=\tfrac1{2\ell}\int_{\R}e^{-u^2}\dd u=\tfrac{\sqrt\pi}{2\ell}$, with
$u=\ell s-1/(2s)$. This is the Cauchy--Schl\"omilch transformation~\cite{AGJMPV}.
\end{proof}

Apply the lemma to each of the $N$ factors in~\eqref{eq:pG}, with a variable $t_e$ for each edge. The
exponent collects into $-\sum_e t_e\ell_e^2$, and this is linear in $G$:
\begin{equation}\label{eq:trace}
\sum_e t_e\ell_e^2=\operatorname{tr}(L_tG),
\end{equation}
where $L_t$ is the weighted Laplacian of $K_{n+1}$ with weight $t_{ij}$ on edge $ij$, with the row and
column of vertex $0$ removed. (For points $x_i$ with $x_0=0$, both sides equal
$\sum_{i<j}t_{ij}\abs{x_i-x_j}^2$; as~\eqref{eq:trace} is a polynomial identity in $G$, it holds for every
symmetric $G$.) All the integrands are positive, so the order of integration may be changed, and the
inner integral over $G$ is the matrix version of $\int_0^\infty e^{-\lambda g}\dd g=1/\lambda$:
\begin{equation}\label{eq:siegel}
\int_{G\succ0}e^{-\operatorname{tr}(LG)}\,\dd G=\Gamma_n\!\left(\frac{n+1}2\right)(\det L)^{-(n+1)/2}
\qquad(L\succ0),
\end{equation}
Siegel's matrix gamma integral; for $L=I$ it is the definition of $\Gamma_n$, and the general case follows
by the substitution $G\mapsto L^{-1/2}GL^{-1/2}$, whose Jacobian is $(\det L)^{-(n+1)/2}$
\cite[Section~2.1]{Mui82}. Its value depends on $t$ only through
$\det L_t$, and Kirchhoff's matrix-tree theorem~\cite{Kir1847} says what that is: the sum, over all
spanning trees $T$ of $K_{n+1}$, of $\prod_{e\in T}t_e$. Call this $\Psi(t)$. Putting the pieces together,
\[
p_n=2^{-n}\pi^{-N/2}\,\Gamma_n\!\left(\frac{n+1}2\right)\int_{\R_+^N}\prod_e t_e^{-1/2}e^{-1/(4t_e)}\;
\Psi(t)^{-(n+1)/2}\,\dd t .
\]

Two small changes give Theorem~\ref{thm:main}. Substitute $t_e=1/(4\beta_e)$, so that
$t_e^{-1/2}e^{-1/(4t_e)}\dd t_e=\tfrac12\beta_e^{-3/2}e^{-\beta_e}\dd\beta_e$. And replace $\Psi$ by its
dual: a spanning tree of $K_{n+1}$ has $n$ edges, so its complement has $L=N-n$, and
\begin{equation}\label{eq:dual}
\Psi(t)=\Bigl(\prod_e t_e\Bigr)\,U(1/t),\qquad U(\beta)=\sum_T\prod_{e\notin T}\beta_e .
\end{equation}
With $t=1/(4\beta)$ this reads $\Psi=4^{-n}U(\beta)/\prod_e\beta_e$, because $U$ is homogeneous of degree
$N-n$. Collecting powers, $\Psi^{-(n+1)/2}$ contributes $4^N\prod_e\beta_e^{(n+1)/2}U(\beta)^{-(n+1)/2}$ (as
$n(n+1)/2=N$), the $N$ substitutions contribute $2^{-N}\prod_e\beta_e^{-3/2}$, and the product is
$2^N\prod_e\beta_e^{(n-2)/2}U(\beta)^{-(n+1)/2}$. This proves~\eqref{eq:main}, with
$C_n=2^{N-n}\pi^{-N/2}\Gamma_n((n+1)/2)$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[line cap=round]
  \begin{scope}
    \coordinate (a) at (90:1.1); \coordinate (b) at (210:1.1); \coordinate (c) at (330:1.1);
    \draw[thick,inkblue] (a) -- node[left,font=\footnotesize,black] {$\beta_1$} (b)
                               -- node[below,font=\footnotesize,black] {$\beta_2$} (c)
                               -- node[right,font=\footnotesize,black] {$\beta_3$} (a);
    \foreach \p in {a,b,c} \fill (\p) circle (1.6pt);
    \node[font=\footnotesize] at (0,-1.35) {$K_3$: one loop};
  \end{scope}
  \begin{scope}[shift={(5,0)}]
    \coordinate (1) at (90:1.5); \coordinate (2) at (210:1.5); \coordinate (3) at (330:1.5); \coordinate (4) at (0,0);
    \draw[thin,gray] (1) -- (2); \draw[thin,gray] (2) -- (4); \draw[thin,gray] (3) -- (4);
    \draw[line width=2.4pt,rust] (1) -- (3); \draw[line width=2.4pt,rust] (1) -- (4); \draw[line width=2.4pt,rust] (2) -- (3);
    \foreach \p/\pos in {1/above,2/below left,3/below right,4/below}{\fill (\p) circle (1.8pt); \node[\pos,font=\footnotesize] at (\p) {$\p$};}
    \node[font=\footnotesize] at (0,-1.35) {$K_4$: three loops};
  \end{scope}
\end{tikzpicture}
\caption{Left: the triangle $K_3$; its three spanning trees each leave out one edge, so
$U=\beta_1+\beta_2+\beta_3$. Right: the tetrahedron $K_4$ drawn flat, as a vacuum Feynman diagram with
four vertices, six lines and three loops. One of its $16$ spanning trees is drawn heavy; the three edges
left out give the monomial $\beta_{12}\beta_{34}\beta_{24}$ of $U$.}
\label{fig:k4}
\end{figure}

\paragraph{The triangle again.} For $n=2$ there are $N=3$ edges, every spanning tree leaves out exactly
one edge, and $U(\beta)=\beta_1+\beta_2+\beta_3$. The power $(n-2)/2$ is $0$, so~\eqref{eq:main} reads
\[
p_2=\frac1{\sqrt\pi}\int_{\R_+^3}\frac{e^{-(\beta_1+\beta_2+\beta_3)}}{(\beta_1+\beta_2+\beta_3)^{3/2}}\,\dd\beta
=\frac1{\sqrt\pi}\int_0^\infty\frac{s^2}{2}\,s^{-3/2}e^{-s}\,\dd s=\frac{\Gamma(3/2)}{2\sqrt\pi}=\frac14,
\]
grouping the $\beta$ by their sum $s$ (the part of the octant with sum at most $s$ has volume $s^3/6$, so the sums between $s$ and $s+\dd s$ take up $\frac{s^2}2\dd s$). The
long road through Gram matrices and spanning trees ends where the short argument of Section~1 did.

\paragraph{The simplex form.} The integrand of~\eqref{eq:main} without the exponential is homogeneous of
degree $N(n-2)/2-(N-n)(n+1)/2=-N/2$. Grouping $\beta$ by its sum in the same way gives
\begin{equation}\label{eq:simplex}
p_n=C_n\,\Gamma(N/2)\int_{\Delta}\frac{\prod_e\sigma_e^{(n-2)/2}}{U(\sigma)^{(n+1)/2}}\,\dd\sigma,
\end{equation}
over the simplex $\Delta=\{\sigma_e\ge0,\ \sum\sigma_e=1\}$ with its Lebesgue measure of total mass
$1/(N-1)!$. This is the form used for computing.

\section{The tetrahedron as a Feynman diagram}\label{sec:feynman}

In a Euclidean quantum field theory with one particle of mass $1$, a vacuum diagram is a graph whose lines
carry momenta $q_e\in\R^D$, conserved at each vertex, so that the free momenta are one $k\in\R^D$ per
independent loop. A line with propagator power $\nu$ contributes $(q_e^2+1)^{-\nu}$. Writing each factor as
$\Gamma(\nu)^{-1}\int_0^\infty\alpha^{\nu-1}e^{-\alpha(q_e^2+1)}\dd\alpha$ and doing the Gaussian integral over
the loop momenta gives the standard parametric representation~\cite[eqs.~(7)--(9) and Section~4]{BW10}:
\[
\int\prod_{\text{loops}}\frac{\dd^Dk}{\pi^{D/2}}\prod_e\frac1{(q_e^2+1)^{\nu}}
=\frac1{\Gamma(\nu)^N}\int_{\R_+^N}\frac{\prod_e\alpha_e^{\nu-1}e^{-\sum\alpha_e}}{U(\alpha)^{D/2}}\,\dd\alpha,
\]
with the same $U$, the sum over spanning trees of the products of the omitted variables. Comparing with
Theorem~\ref{thm:main}: $\nu-1=(n-2)/2$ and $D/2=(n+1)/2$.

\begin{corollary}\label{cor:feynman}
$p_n=C_n\,\Gamma(n/2)^N\,T_n$, where $T_n$ is the vacuum diagram of the complete graph $K_{n+1}$ in
dimension $D=n+1$, with all masses $1$ and every propagator raised to the power $n/2$.
\end{corollary}

\paragraph{The same fact in position space.} The ingredients of Theorem~\ref{thm:main} are known. In dimension $n+1$ the Fourier transform of $(q^2+1)^{-n/2}$ is a
constant times $e^{-\ell}/\ell$, and Lebesgue measure on the positions of $n+1$ points becomes, up to rigid motions, a constant times $\prod_e\ell_e\,\dd\ell_e$ on the set of realisable lengths.
The second statement is a case of the distance-geometry measure of David, Duplantier and Guitter~\cite[eqs.~(5)--(6)]{DDG93}, whose determinant factor has exponent $0$ in exactly this
dimension; Baratin and Freidel state it for four points in $\R^4$ and use it to write Feynman diagrams as integrals over edge lengths~\cite[eq.~(5)]{BF07}. Multiplied together, the powers of $\ell_e$ cancel and
the density $\prod_ee^{-\ell_e}$ of the exponential pieces is left. What we add is the
observation that this is the broken stick, with the constant $C_n$ and an elementary proof.

\begin{table}[ht]
\centering
\begin{tabular}{cccccl}
\toprule
$n$ & lines $N$ & loops $N-n$ & dimension $D$ & power $\nu$ & $p_n$\\
\midrule
$2$ & $3$ & $1$ & $3$ & $1$ & $1/4$\\
$3$ & $6$ & $3$ & $4$ & $3/2$ & $0.0125749944\ldots$\\
$4$ & $10$ & $6$ & $5$ & $2$ & $1.0584\times10^{-4}$ (Monte Carlo)\\
\bottomrule
\end{tabular}
\caption{The diagram behind each $p_n$. For the triangle, $T_2=\int\dd^3k/\pi^{3/2}\,(k^2+1)^{-3}=
\Gamma(3/2)/\Gamma(3)=\sqrt\pi/4$ and $C_2=1/\sqrt\pi$, so $p_2=1/4$ once more.}
\label{tab:diagrams}
\end{table}

For the tetrahedron, $C_3\Gamma(3/2)^6=(4/\pi)(\pi^3/64)=\pi^2/16$, which is the formula $p_3=\pi^2T/16$ of the
introduction. Table~\ref{tab:diagrams} lists the first three cases. The tetrahedron diagram with equal
masses has a long history in particle physics, where it appears at three loops. With every power equal
to $1$ in four dimensions, and masses $0$ or $1$, Broadhurst reduced its finite part to a few constants built
from the sixth root of unity, such as $\zeta(3)$ and the Clausen value $\mathrm{Cl}_2(\pi/3)$~\cite{Bro99}.
The power $3/2$ that the broken stick asks for is not among the cases treated there, and we have found no
evaluation of it.

\section{An exact series for the tetrahedron}\label{sec:series}

There is another way to write $p_3$, which gives as many digits as one likes. It needs only $\pi$, the number
$\tau=\Gamma(1/4)^4/(16\pi)=3.43759\ldots$, and a simple rule. Attach to each pair of positive integers $(a,b)$ two
numbers $(H_{a,b},F_{a,b})$, starting from
\begin{equation}\label{eq:seeds}
\begin{array}{c|ccc}
(a,b) & (1,1) & (1,2)\text{ and }(2,1) & (2,2)\\ \hline
H & \tau & \pi^2/4 & \pi/2\\
F & -\tau/2+\pi^2/(8\tau) & -\pi^2/8 & -\pi/3
\end{array}
\end{equation}
and increasing $a$ by $2$ through
\begin{equation}\label{eq:move}
H_{a+2,b}=H_{a,b}+\frac{F_{a,b}}a,\qquad F_{a+2,b}=\frac{a\,F_{a,b}-b\,H_{a+2,b}}{a+b+1}.
\end{equation}
To increase $b$ by $2$, exchange the roles of $a$ and $b$. Now let, with $a=i+1$ and $b=j+2$,
\begin{equation}\label{eq:moments}
\mu_n=\sum_{i+j=n}\binom ni c_{ij},\qquad
c_{ij}=\frac2b\Bigl[\Bigl(H_{a+2,b}+\frac{F_{a+2,b}}{a+2}\Bigr)F_{a,b}-H_{a+2,b}F_{a+2,b}\Bigr] .
\end{equation}

\begin{theorem}\label{thm:series}
$\displaystyle p_3=\frac{32}{81}\sum_{k=0}^\infty\binom{k+4}4\frac{d_k}{3^k}$, where
$\displaystyle d_k=\sum_{n=0}^k(-1)^n\binom kn\mu_n$. Stopping after the term $k=J\ge7$ leaves an error of at most
$1344\binom{J+5}4/3^{J+6}$.
\end{theorem}

\begin{table}[ht]
\centering
\begin{tabular}{rll}
\toprule
$J$ & sum up to $k=J$ & error at most\\
\midrule
$10$ & $0.0125748943290055512739\ldots$ & $4.3\times10^{-2}$\\
$20$ & $0.0125749944157384859888\ldots$ & $6.7\times10^{-6}$\\
$40$ & $0.0125749944166988331472\ldots$ & $2.3\times10^{-14}$\\
$80$ & $0.0125749944166988331474\ldots$ & $2.6\times10^{-32}$\\
\bottomrule
\end{tabular}
\caption{The series of Theorem~\ref{thm:series}. The stated error bound is generous.}
\label{tab:series}
\end{table}

The proof has three steps. Two spheres replace the lengths, a vector field on the sphere gives the
rule~\eqref{eq:move}, and the starting values are classical integrals.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.25,line cap=round]
  \coordinate (1) at (0,0); \coordinate (2) at (3,0); \coordinate (3) at (1.1,1.5);
  \coordinate (4u) at (2.0,1.05); \coordinate (4d) at (2.0,-1.05);
  \fill[softblue] (1) -- (2) -- (3) -- cycle;
  \draw[thick,inkblue] (1) -- (2) -- (3) -- cycle;
  \draw[thick,rust,dashed] (1) -- (4u) -- (2); \draw[thick,rust,dashed] (1) -- (4d) -- (2);
  \draw[->,>=Stealth,rust] (3.45,0.75) to[bend left=60] (3.45,-0.75);
  \node[right,font=\footnotesize,rust,align=left] at (3.85,0) {face $124$\\turns about $12$};
  \draw[densely dotted,thick] (3) -- node[above right,font=\footnotesize,pos=0.6] {shortest} (4u);
  \draw[densely dotted,thick] (3) -- node[left,font=\footnotesize,pos=0.7] {longest} (4d);
  \foreach \p/\lab/\pos in {1/1/left,2/2/right,3/3/above,4u/4/above right,4d/4/below right}{\fill (\p) circle (1.5pt); \node[\pos,font=\footnotesize] at (\p) {$\lab$};}
\end{tikzpicture}
\caption{Two faces hinged on edge $12$. As the face $124$ turns, the length $\abs{x_3x_4}$ runs over an
interval whose ends are the two flat positions (dashed). A tetrahedron exists exactly when the sixth length
lies inside this interval.}
\label{fig:hinge}
\end{figure}

\paragraph{Step 1: two spheres.} Hold the edge $12$ and hinge the other two vertices on it, as in
Figure~\ref{fig:hinge}. Let $\rho=\frac12(\ell_{13}+\ell_{23}+\ell_{14}+\ell_{24})$ and write
\[
\ell_{13},\ell_{23}=\tfrac12\rho(1+u\pm d),\qquad \ell_{14},\ell_{24}=\tfrac12\rho(1-u\pm e),\qquad
\ell_{12}=\rho\alpha,\qquad \ell_{34}=\rho\beta .
\]
Dividing all six lengths by $\rho$ gives a scaled figure in which the four outer edges have sum $2$, and $\alpha$, $\beta$ are the lengths of the edges $12$ and $34$.
The faces $123$ and $124$ exist, and are not flat, exactly when $\abs d,\abs e<\alpha<1-\abs u$. The tetrahedron then exists exactly
when $\beta$ lies strictly between its values $\beta_-<\beta_+$ in the two flat positions, with $3$ and $4$ on the same
side of the line $12$ and on opposite sides. The change of variables has Jacobian $\rho^5/2$ (a factor $2\rho^3$ from the
common scale, $\frac14$ from $u,d,e$, and $\rho^2$ from $\alpha,\beta$), and the sum of the lengths is
$\rho(2+\alpha+\beta)$. Integrating the density $e^{-\sum\ell}$ over $\rho$ and then over $\beta$ gives
\begin{equation}\label{eq:flat}
p_3=12\int\bigl[(2+\alpha+\beta_-)^{-5}-(2+\alpha+\beta_+)^{-5}\bigr]\,\dd u\,\dd\alpha\,\dd d\,\dd e .
\end{equation}

Take two points on the unit sphere, with polar angles $\theta,\theta'$ and azimuths $\varphi,\varphi'$. Write
$x=\cos\theta$, $s=\sin\theta$, $r=\sqrt{1-s^2\cos^2\varphi}$, and $x',s',r'$ in the same way for the second point, and put
\[
u=xx',\qquad \alpha=ss',\qquad d=\alpha\cos(\varphi-\varphi'),\qquad e=\alpha\cos(\varphi+\varphi') .
\]
Put the midpoint of the scaled edge $12$ at the origin, with the edge along the first axis. A triangle on this edge whose
other two sides have sum $\Sigma$ and difference $\Delta$ has its apex at distance $\Sigma\abs\Delta/(2\alpha)$ along the axis
and height $\frac1{2\alpha}\sqrt{(\Sigma^2-\alpha^2)(\alpha^2-\Delta^2)}$. Since
$(1\pm u)^2-\alpha^2=(x\pm x')^2$, the apexes $3$ and $4$ in a flat position can be placed at
\begin{gather*}
\tfrac12\bigl((1+u)\cos(\varphi-\varphi'),\,(x+x')\sin(\varphi-\varphi')\bigr),\\
\tfrac12\bigl((1-u)\cos(\varphi+\varphi'),\,(x-x')\sin(\varphi+\varphi')\bigr) .
\end{gather*}
The two coordinate differences are $xx'\cos\varphi\cos\varphi'+\sin\varphi\sin\varphi'$ and
$x'\sin\varphi\cos\varphi'-x\cos\varphi\sin\varphi'$, and their squares add up to
$(x^2\cos^2\varphi+\sin^2\varphi)(x'^2\cos^2\varphi'+\sin^2\varphi')=(rr')^2$. So almost every choice of the four angles describes one of the two flat positions, and in it the apexes are $rr'$ apart.
They are on the same side of the edge, so that $rr'=\beta_-$, exactly when
\[
(x^2-x'^2)\sin(\varphi-\varphi')\sin(\varphi+\varphi')=(s'^2-s^2)(\cos^2\varphi'-\cos^2\varphi)
\]
is positive. When it is negative they are on opposite sides and $rr'=\beta_+$.

It remains to count and to change variables. For almost every admissible $(u,\alpha)$ the numbers $x^2,x'^2$ are the two roots of a
quadratic with sum $1+u^2-\alpha^2>2\abs u$ and product $u^2$, both in $(0,1)$. That gives two orders and two choices of
sign, so four pairs $(x,x')$. For each of them, almost every admissible $(d,e)$ comes from eight pairs of azimuths, four for each flat position.
So almost every point of~\eqref{eq:flat} is covered $16$ times for $\beta_-$ and $16$ times for $\beta_+$. The Jacobian is
\[
\Bigl|\frac{\partial(u,\alpha)}{\partial(x,x')}\Bigr|\,\Bigl|\frac{\partial(d,e)}{\partial(\varphi,\varphi')}\Bigr|\,ss'
=\frac{\abs{x^2-x'^2}}{\alpha}\cdot2\alpha^2\abs{\cos^2\varphi'-\cos^2\varphi}\cdot\alpha=2\abs\omega,
\]
where
\[
\omega=s^2s'^2(s'^2-s^2)(\cos^2\varphi'-\cos^2\varphi)
\]
has exactly the sign that~\eqref{eq:flat} asks for. By symmetry the $64$ products of octants contribute equally, and
$12\cdot2\cdot64/16=96$. Hence
\begin{equation}\label{eq:angles}
p_3=96\int_{[0,\pi/2]^4}\frac{\omega}{(2+t)^5}\,\dd\theta\,\dd\varphi\,\dd\theta'\,\dd\varphi',\qquad t=ss'+rr' .
\end{equation}

\paragraph{The series.} Here $0\le t\le2$, so $\abs{1-t}\le1$, and the binomial series of $(2+t)^{-5}=(3-(1-t))^{-5}$ converges
uniformly. Integrating it term by term gives the series of Theorem~\ref{thm:series}, with
\[
\mu_n=\int\omega\,t^n,\qquad d_k=\int\omega\,(1-t)^k ,
\]
as $96/3^5=32/81$. Since $\abs\omega\le1$, we have $\abs{d_k}\le(\pi/2)^4<7$. The numbers $B_k=\binom{k+4}4\,3^{-k}$
satisfy $B_{k+1}/B_k=(k+5)/(3k+3)\le\frac12$ for $k\ge7$, so the error after $k=J$ is at most
$\frac{32}{81}\cdot7\cdot2\binom{J+5}4\,3^{-J-1}=1344\binom{J+5}4/3^{J+6}$. It remains to show that $\mu_n$ is given
by~\eqref{eq:moments}.

\paragraph{Step 2: the rule.} Let $\Omega$ be the octant $x,y,z>0$ of the unit sphere, with
$(x,y,z)=(\cos\theta,\sin\theta\cos\varphi,\sin\theta\sin\varphi)$. Then $s^2=1-x^2$, $r^2=1-y^2$ and the area element is
$\dd A=s\,\dd\theta\,\dd\varphi$. For positive integers $a,b$ put $w=s^{a-2}r^{b-2}$ and define
\begin{equation}\label{eq:HF}
H_{a,b}=\int_\Omega w\,\dd A,\qquad F_{a,b}=-a\int_\Omega x^2w\,\dd A .
\end{equation}
Then also
\begin{equation}\label{eq:sym}
F_{a,b}=-b\int_\Omega y^2w\,\dd A .
\end{equation}
To see this, take the tangent field $V=\bigl(x(y^2+z^2),\,-y(x^2+z^2),\,z(y^2-x^2)\bigr)$, whose divergence on the sphere is
$2(y^2-x^2)$. Since $V\cdot\nabla\log w=-(a-2)x^2+(b-2)y^2$, the divergence of $wV$ is $(by^2-ax^2)w$. Each component of
$V$ vanishes on the matching side of $\Omega$, so nothing flows out through the sides. The weight can be singular at
the two corners $x=1$ and $y=1$, but there it grows at most like the inverse distance while $V$ tends to $0$, so the flux through a small arc
around a corner tends to $0$. The divergence theorem gives~\eqref{eq:sym}, and with it the symmetry between $a$ and $b$.

The first half of~\eqref{eq:move} is $\int s^2w\,\dd A=\int w\,\dd A-\int x^2w\,\dd A$. For the second half, take the
tangent field $(xz^2,0,-zx^2)$ with the weight $s^2w$. Its divergence is $z^2-x^2$, and the same argument gives
\[
\int_\Omega(z^2-x^2)\,s^2w\,\dd A=a\int_\Omega x^2z^2\,w\,\dd A .
\]
Put $z^2=s^2-y^2$ on both sides. Writing $H=H_{a+2,b}$ and $G=F_{a+2,b}$, we have $\int x^2s^2w=-G/(a+2)$,
$\int y^2s^2w=-G/b$, $\int s^4w=H+G/(a+2)$ and $\int x^2y^2w=\int(1-s^2)y^2w=(G-F_{a,b})/b$. The identity becomes
$bH+(a+b+1)G=aF_{a,b}$, which is the second half of~\eqref{eq:move}.

For the moments, expand $t^n=(ss'+rr')^n$. With $a=i+1$ and $b=j+2$ the measure $s^ir^j\,\dd\theta\,\dd\varphi$ is
$w\,\dd A$, and $\omega=(s'^2-s^2)(s^2y'^2-s'^2y^2)$. Multiplying out gives four products of integrals over the two
octants, equal in pairs, and
\[
\int\omega\,(ss')^i(rr')^j=2\Bigl[\int s^2w\int s^2y^2w-\int s^4w\int y^2w\Bigr]=c_{ij} .
\]

\paragraph{Step 3: the starting values.} For $b=2$ the integrals~\eqref{eq:HF} are elementary, as $\dd A$ is
$\dd x\,\dd\varphi$: they give $H_{1,2}=\pi^2/4$, $H_{2,2}=\pi/2$ and $F_{a,2}=-aH_{a,2}/(a+1)$. By symmetry this
leaves only $(1,1)$. The two numbers needed there are known in physics: $\frac4{\pi^2}H_{1,1}=1.3932\ldots$ is the value at the origin
of the Green function of the body-centred cubic lattice~\cite{Gut10}, and $-\frac8{\pi^2}F_{1,1}=1.1023\ldots$ is that value minus the one at the site $(2,0,0)$, which is the resistance tabulated in~\cite[Table~1]{Asa13}. Here
is a short derivation of both.

Let
\[
K(m)=\int_0^{\pi/2}\frac{\dd v}{\sqrt{1-m\sin^2v}},\qquad L(t)=\int_0^{\pi/2}K(t\sin^2v)\,\dd v\quad(0\le t\le1) .
\]
The first is the complete elliptic integral. Then $H_{1,1}=\int\!\!\int\dd\theta\,\dd\varphi/r=L(1)$. Expanding
in powers of $t$ and integrating term by term,
\[
L(t)=\frac{\pi^2}4\sum_{n\ge0}\biggl(\frac{(\frac12)_n}{n!}\biggr)^{\!3}t^n,\qquad\text{so that}\qquad
-F_{1,1}=\int_0^{\pi/2}\cos^2\theta\,K(\sin^2\theta)\,\dd\theta=\frac12\int_0^1L(t)\,\dd t,
\]
because $\int\cos^2\theta\sin^{2n}\theta\,\dd\theta=\frac1{2n+2}\int\sin^{2n}\theta\,\dd\theta$. We need the identity
\[
L\bigl(4m(1-m)\bigr)=K(m)^2\qquad(0\le m\le\tfrac12) .
\]
Clausen's formula~\cite{Cla1828} says that $\frac{4}{\pi^2}L(t)$ is the square of the hypergeometric series ${}_2F_1(\frac14,\frac14;1;t)$. With $t=4m(1-m)$ this series equals $\frac2\pi K(m)$: both
are analytic near $m=0$ with value $1$ there, and both satisfy $(m(1-m)y')'=\frac14y$, the equation of $K$.
The identity extends to $m=\frac12$ by monotone convergence. The substitution
$\sin^2v=2y^2/(1+y^2)$ gives
\[
K(\tfrac12)=\sqrt2\int_0^1\frac{\dd y}{\sqrt{1-y^4}}=\frac{\sqrt2}4\,\mathrm B(\tfrac14,\tfrac12)=\frac{\Gamma(1/4)^2}{4\sqrt\pi},
\]
hence $H_{1,1}=K(\frac12)^2=\tau$. With $P=m(1-m)$, so that $(PK')'=\frac14K$, the substitution $t=4P$ gives
\[
-F_{1,1}=2\int_0^{1/2}P'K^2\,\dd m=2\Bigl[PK^2-4(PK')^2\Bigr]_0^{1/2}=\tfrac12\bigl(K(\tfrac12)^2-K'(\tfrac12)^2\bigr) .
\]
Legendre's relation can be written $P\,\bigl(K'(m)K(1-m)+K(m)K'(1-m)\bigr)=\pi/4$ . Indeed the left side is constant by the equation of $K$. As $m\to0$ its first term tends to $0$, because $K(1-m)$ grows only like
$\log(1/m)$, and the second tends to $\frac\pi2\cdot\frac12$, because $2P\,K'(1-m)=E(1-m)-m\,K(1-m)\to E(1)=1$, where $E(m)=\int_0^{\pi/2}\sqrt{1-m\sin^2v}\,\dd v$. The relation gives $K'(\frac12)=\pi/(2K(\frac12))$ at $m=\frac12$, so
$F_{1,1}=-\tau/2+\pi^2/(8\tau)$. This completes the proof of Theorem~\ref{thm:series}. \qed

\paragraph{Counting integer tetrahedra.} The same number governs a counting problem. Let $t_m$ be the number, up to congruence, of tetrahedra whose six edge
lengths are positive integers with sum $m$ (sequence A208454 of the OEIS~\cite{OEIS}). East, Hendriksen and Park computed $t_m$ for every $m\le3000$ and for selected $m$ up to $20\,000$, and conjectured, stressing that the constant
was tentative, that $t_m\sim m^5/229024$~\cite[Conjecture~4.1]{EHP21}. Z.~He announced that $t_m=\frac{p_3}{2880}m^5+o(m^4)$ and that $229024$ is slightly too small~\cite{He26b}. We have seen only the abstract and do not use the error term. The leading term is easy to see:
about $m^5/120$ six-tuples of positive integers have sum $m$, a proportion tending to $p_3$ of them give a tetrahedron in our fixed order, and all but $O(m^4)$ tetrahedra are counted $24$ times,
once for each numbering of the vertices. Theorem~\ref{thm:series} supplies the constant to any accuracy:
\[
t_m\sim\frac{p_3}{2880}\,m^5=\frac{m^5}{229025.946617959\ldots} .
\]
The computed counts fit it well: in the tables of~\cite{EHP21}, $m^5/t_m$ exceeds $2880/p_3$ by $62.1$, $10.7$ and $3.9$ at $m=3000$, $10\,000$ and $20\,000$.

\section{Numbers}\label{sec:numbers}

\paragraph{The tetrahedron.} The series of Theorem~\ref{thm:series} gives, with $J=230$,
\begin{align*}
p_3={}&0.01257499441669883314740796860330301590400848644815\\
&\phantom{0.}266787885285163492071491483148535865750813675903780\ldots
\end{align*}
Two numerical integrations that do not use the series, and share only the reduction to exponential lengths, agree with it to
within $10^{-12}$.

The first works in the lengths. Hold the two faces that meet along edge $12$ and rotate one about that
edge, as in Figure~\ref{fig:hinge}. The opposite edge $34$ then takes every length between its values in
the two flat positions, and no others, so the sixth exponential length can be integrated out exactly. Scaling
out the length of edge $12$ leaves a four-dimensional integral over the positions of the two apexes.
In elliptic coordinates its integrand is smooth except where the two apexes project to the same point, and
polar coordinates centred there with Gauss quadrature give $0.0125749944167$; raising the inner order from
$24$ to $40$ and the outer from $16$ to $24$ moves the result by less than $4\times10^{-13}$.

The second integrates the simplex form~\eqref{eq:simplex} with $n=3$. Splitting $\Delta$ into six sectors
according to its largest coordinate and putting $\sigma=s^2$ in the others gives a bounded integrand, and
product Gauss rules of orders $24,28,\dots,44$ give $0.0125749944383$, $\ldots44216$, $\ldots44180$,
$\ldots44171$, $\ldots44168$, $\ldots44168$, settling on the same value from above.

In what follows $a\pm b$ means an estimate $a$ with estimated standard error $b$. A plain Monte Carlo simulation of the fixed-order question, testing the Cayley--Menger condition for
$3\times10^8$ random sticks (NumPy generator, seed $1$), gives $0.012576\pm0.000006$. The value $1/79=0.0126582$ reported
in~\cite{MO} is $0.66\%$ too high, which is $13$ standard errors of that simulation. Against Zare's
polytope, of volume $1/54$, the Cayley--Menger condition keeps $54p_3\approx 68\%$.

\paragraph{The $4$-simplex.} Monte Carlo on both sides of Theorem~\ref{thm:main} for $n=2,3,4$, with
$2\times10^7$ samples each, agrees within one standard error in every case. For $n=4$ the integral side
gives $p_4=1.0584\times10^{-4}$ with standard error $2\times10^{-8}$ (seed $142983$), and the direct simulation of ten
exponential lengths gives $(1.069\pm0.023)\times10^{-4}$.

\paragraph{Any order.} The question as Dickman asked it~\cite{MO} lets the six pieces be placed on the
edges in whichever order works. Up to the symmetries of the tetrahedron there are $30$ essentially
different orders, and the event is the union of their $30$ events. Randomised quasi-Monte Carlo over this
union gives $0.0652817\pm0.0000003$ (Sobol points, $16$ random shifts of $2^{26}$ points each, seed $1$, plain average; version 1 quoted $0.0652818\pm0.0000004$ from pooled runs). This agrees with the estimates of 2013 on Mathematics Stack Exchange: $0.06528$ by
leonbloy, who also reduced the $720$ orders to $30$~\cite{Leo}, and $0.0652823$ by Sasha, with a stated error of $0.0000113$ that corresponds to a very high confidence level and not to one standard error~\cite{Sas}. Z.~He announced a formula for this probability as a finite-dimensional integral over ordered gaps, with a certified error bound for its evaluation~\cite{He26c}; the abstract quotes no value.

\section{What is left}\label{sec:left}

No finite closed form is known for $p_3$ or for the unordered probability. With $300$ digits from
Theorem~\ref{thm:series}, a search by the PSLQ algorithm found no integer relation with coefficients up to $10^8$ between $p_3$
and the $19$ numbers $1$, $\pi$, $\pi^2$, $\pi^3$, $\pi^4$, $\sqrt2$, $\sqrt3$, $\log2$, $\log3$, $\pi\sqrt3$, $\pi^3\sqrt3$,
$\pi^2\log2$, $\pi^2\log3$, $\zeta(3)$, Catalan's constant, $\mathrm{Cl}_2(\pi/3)$, $\sqrt3\,\mathrm{Cl}_2(\pi/3)$, $\tau^2$ and
$\pi^4/\tau^2$. This is numerical evidence and not a proof. A closed form for $p_3$ would also be one
for an equal-mass three-loop diagram with half-integer powers, and the methods that
evaluate such diagrams~\cite{Bro99,BW10} are natural tools. The unordered probability is a union of $30$
such events and is unlikely to be simpler.

\paragraph{Verification.} Lean~4 with Mathlib~\cite{mathlib} checks the algebra used in Theorem~\ref{thm:main} for the triangle and the tetrahedron, using only the standard axioms. It does not
state the theorem itself or define the probability. The checked facts are the map~\eqref{eq:gram}
and its determinant, identity~\eqref{eq:trace}, the expansion of $\det L_t$ for $K_3$ and $K_4$ into explicitly written polynomials, the count of $16$ three-edge subsets of $K_4$ other than its four triangles, the duality~\eqref{eq:dual}, the substitution
$t_e=1/(4\beta_e)$, the homogeneity degree, the constants $C_2=1/\sqrt\pi$, $C_3=4/\pi$ and
$C_3\Gamma(3/2)^6=\pi^2/16$, and the final gamma-function value $1/4$ for the triangle. The analytic inputs (the exponential representation of a broken
stick, Schoenberg's criterion, Lemma~\ref{lem:schwinger} and Siegel's integral) are quoted, and Theorem~\ref{thm:series} is
proved here by hand and not in Lean. Python programs
sum the series of Theorem~\ref{thm:series}, compute $p_3$ by the two methods of Section~\ref{sec:numbers}, test Theorem~\ref{thm:main} by Monte Carlo for
$n=2,3,4$, and compare the results with the numbers stated here, using smaller samples for the Monte Carlo ones; deliberately wrong variants of the programs fail those
checks. A C program computes the unordered probability. An independent program, sharing no code with the
others, rechecks the values, the formula~\eqref{eq:moments} for $c_{ij}$ with $i,j\le5$ and the integral~\eqref{eq:angles} by quadrature, Zare's $1/54$, and the unordered probability over all $720$ orders.
Everything is at \url{https://github.com/jvvk/mathematics/tree/main/broken-stick-feynman}.

\paragraph{Acknowledgements.} Benjamin Dickman asked the question; Douglas Zare, Kirill, leonbloy and Sasha
contributed the polytope bound and the earlier numbers. The three papers of Z.~He~\cite{He26,He26b,He26c} are no longer available; we cite them from their abstracts, which are still in the DataCite registry. Prepared with AI assistance.

\bigskip
\noindent Vamshi Jandhyala, London, UK.

\end{document}